\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A universal lower bound for Lipschitz almost extension from sphere nets}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\clip}{\operatorname{clip}}
\title{A universal lower bound for Lipschitz almost extension from sphere nets}
\author{}
\date{}
\begin{document}
\maketitle
\vspace{-36pt}
{\centering\small
\emph{No human authorship is claimed.}\\
Siyuan Li initiated and led the project, setting its research goals and acceptance criteria.\par}
\begin{abstract}
Let $X$ be an $n$-dimensional real normed space and let $L,A\ge1$.
Suppose that for every $\varepsilon>0$, every $1$-Lipschitz map from
an $\varepsilon$-net of the unit sphere of $X$ into any normed space
can be approximated on the net within $A\varepsilon$ by an
$L$-Lipschitz map on $X$. We prove that $A\ge\sqrt n/(3072L^2)$.
Thus for fixed $L$ the error coefficient must grow at least as fast
as the square root of the dimension, whatever the norm on $X$.
This answers both parts of Naor's Question~13.

The proof assigns a target coordinate to each edge of a sign cube
mapped into the sphere. In an average over vertices, the two ends of
each edge contribute this coordinate with opposite signs. Only the
difference of its values remains, and the Lipschitz bound keeps
that difference small on short edges.

For $X=\ell_q^n$ with $2\le q\le\infty$ and $L>4$ we show that
$A=2+8\pi\sqrt n/(L-4)$ suffices. This gives the matching order
$\sqrt n$ uniformly in $q$ for each such $L$, answering Naor's
Question~14.
\end{abstract}

\section{Results}

Let $X$ be a real normed space of dimension $n\ge1$, with unit sphere
$S_X$. For $\varepsilon>0$, an $\varepsilon$-net $N\subseteq S_X$
satisfies
\[
 \inf_{a\in N}\norm{x-a}\le\varepsilon\quad(x\in S_X),\qquad
 \norm{a-b}\ge\varepsilon\quad(a,b\in N,\ a\ne b).
\]
Compactness gives a finite cover of $S_X$ by open balls of radius
$\varepsilon/2$, each containing at most one point of any separated
set with separation at least $\varepsilon$. Thus nets are finite, and we obtain one by
taking a maximal $\varepsilon$-separated subset of $S_X$.

Following \cite[Definition~8 and p.~12]{N}, call $(L,A)\in[1,\infty)^2$
an \emph{$X$-almost extension pair} if for every $\varepsilon>0$,
every such net $N$, every real normed space $Y$ and every
$1$-Lipschitz $f:N\to Y$, there exists an $L$-Lipschitz $F:X\to Y$
with
\[
 \max_{a\in N}\norm{F(a)-f(a)}_Y\le A\varepsilon.
\]
The target need not be complete.

\begin{theorem}\label{thm:lower}
Every $X$-almost extension pair $(L,A)$ satisfies, with $m=n-1$,
\[
 m\le512\sqrt{2m}\,L(A+L+1),\qquad A\ge\frac{\sqrt n}{3072L^2}.
\]
\end{theorem}

In particular, for each fixed $L>1$ one may take
$a_n(L)=(3072L^2)^{-1}n^{1/2}$ in \cite[Question~13]{N}.
This tends to infinity with a universal exponent.

\begin{theorem}\label{thm:upper}
Let $2\le q\le\infty$, $n\ge1$ and $L>4$. Then
\[
 \left(L,\,2+\frac{8\pi\sqrt n}{L-4}\right)
\]
is an $\ell_q^n$-almost extension pair.
\end{theorem}

Writing $A_L(X)$ for the infimum of the admissible $A$ at fixed $L$,
we obtain $A_L(\ell_q^n)\asymp_L\sqrt n$ for every fixed $L>4$,
uniformly over $2\le q\le\infty$. This answers the dimension
question in \cite[Question~14]{N}. It also shows that no larger
universal exponent is possible in Question~13. We do not address
the optimal dependence on $L$.

\paragraph{Related work.}
Naor \cite[Corollary~12]{N} gives lower bounds involving type and
cotype, and in Question~14 attributes an upper bound $K_q\sqrt n$
for sufficiently large $L$ to Naor and Schechtman.
The note added in proof in \cite[p.~141]{Book} announces results of
Braverman and Naor on the exact extension modulus of every normed
space and on sharpness of Bourgain's almost extension theorem in
the worst case. We have not obtained the full texts of the two
manuscripts cited there and in Question~14. We make no priority claim.

For exact extension from Euclidean nets, Ma \cite[p.~3]{Ma}
uses a target norm that takes the maximum of a scaled coordinate
supremum and the norm of a linear image. Separation controls the
first part on the net. We use the same principle. Our linear image
records one signed sum at each vertex of a cube. On the prescribed
data each sum is large at its own vertex, whereas any $L$-Lipschitz
map into this target has small average signed sum by pairing the two ends of
each edge. The discrepancy forces a large approximation error.

\section{A chart and a family of linear functionals}

Assume $n\ge2$ and put $m=n-1$. Choose $e\in S_X$ and a norm-one
linear functional $\varphi$ with $\varphi(e)=1$ by Hahn--Banach.
Set $H=\ker\varphi$ with its inherited norm, and write $B_H$ for its
closed unit ball. Define
\[
 u(h)=\frac{e+h}{\norm{e+h}}\quad(h\in H),\qquad
 z(x)=\frac{x-\varphi(x)e}{\max\{1/2,\varphi(x)\}}\quad(x\in X).
\]
Then $u:H\to S_X$ is $2$-Lipschitz. Indeed, $\norm{e+h}\ge1$,
and for nonzero $a,b$ the triangle inequality gives
\[
 \norm a\left\|\frac a{\norm a}-\frac b{\norm b}\right\|
 \le\norm{a-b}+\big|\norm a-\norm b\big|\le2\norm{a-b}.
\]
For $h\in B_H$ we have $\varphi(u(h))=1/\norm{e+h}\ge1/2$,
so $z(u(h))=h$. Finally, $z:S_X\to H$ is $12$-Lipschitz.
In fact its numerator is $2$-Lipschitz and its denominator $b(x)$
is $1$-Lipschitz. For $x,y\in S_X$ we have $\norm{z(y)}\le4$, whence
\[
 \tfrac12\norm{z(x)-z(y)}
 \le b(x)\norm{z(x)-z(y)}
 \le2\norm{x-y}+|b(x)-b(y)|\norm{z(y)}
 \le6\norm{x-y}.
\]

\begin{lemma}\label{lem:frame}
For $I=\{1,\ldots,2m\}$ there are $v_i\in B_H$ and linear
functionals $p_i$ on $H$ such that
\[
 |p_i(v_i)|\le1,\qquad \sum_{i\in I}p_i(v_i)=m,\qquad
 \sum_{i\in I}|p_i(h)|\le\sqrt{2m}\,\norm h\quad(h\in H).
\]
\end{lemma}
\begin{proof}
Fix linear coordinates on $H$. Among all $2m$-tuples in $B_H$
choose one maximizing the determinant of
$Q=\sum_i v_iv_i^{\mathsf T}$. Compactness gives a maximizer,
and a scaled basis followed by zeros gives a positive determinant.
Thus $Q$ is positive definite. Put $R=Q^{-1}$ and
$p_i(h)=v_i^{\mathsf T}Rh$. Then
\[
 \sum_i p_i(v_i)=\operatorname{tr}(RQ)=m,\qquad
 \sum_i p_i(h)^2=h^{\mathsf T}RQRh=h^{\mathsf T}Rh.
\]
For $h\in B_H$, replacing $v_i$ by $h$ gives
\[
 1\ge\frac{\det(Q+hh^{\mathsf T}-v_iv_i^{\mathsf T})}{\det Q}
 =(1+h^{\mathsf T}Rh)(1-p_i(v_i))+p_i(h)^2 .
\]
Indeed, put $U=(h,v_i)$ and $V=(h,-v_i)^{\mathsf T}$ in column
notation. The ratio equals $\det(I_m+RUV)=\det(I_2+VRU)$,
as follows by eliminating either off-diagonal block of
$\left(\begin{smallmatrix}I_m&RU\\-V&I_2\end{smallmatrix}\right)$.
Dropping the square and summing gives
$2m\ge (1+h^{\mathsf T}Rh)(2m-m)$.
Hence $\sum_i p_i(h)^2\le1$ on $B_H$, which gives the diagonal
bounds by taking $h=v_i$. Homogeneity and Cauchy--Schwarz give
the last assertion.
\end{proof}

\section{A target indexed by cube edges}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
For $n=1$ the result follows from $L,A\ge1$. Otherwise use the
chart and the vectors and functionals of Lemma~\ref{lem:frame}.
Set
\[
 d=\sqrt{2m},\quad D=12d,\quad K=16L,\quad
 t=\frac1{2m},\quad \varepsilon=2Kt.
\]
For $s\in\Omega=\{-1,1\}^I$, let $s^{(i)}$ flip its $i$th sign
and let $s^{-i}$ set that sign to $-1$.
The two endpoints of the $i$th edge through $s$ share the label
$(s^{-i},i)$. On the space $Y$ of real arrays $w=(w_{s,i})$
indexed by $\Omega\times I$, put
\[
 B_s(w)=\sum_{i\in I}s_i w_{s^{-i},i},\qquad
 \norm w_Y=\max\left\{K\norm w_\infty,\,
                  D^{-1}\max_{s\in\Omega}|B_s(w)|\right\}.
\]
This is a norm since the first term is a norm and the second a seminorm.

In $H$ define the vertices and edge midpoints
\[
 h_s=t\sum_j s_jv_j,\qquad c_{s,i}=t\sum_{j\ne i}s_jv_j.
\]
Every $h_s$ lies in $B_H$ since $2mt=1$. Write $x_s=u(h_s)$.
The points $x_s$ need not be distinct.
Let $\clip_t$ denote truncation to $[-t,t]$, and on the sphere define
\[
 g(x)_{s,i}=\clip_t\big(p_i(z(x)-c_{s,i})\big).
\]
At $x_s$ the argument for the coordinate $(s^{-i},i)$ equals
$ts_i p_i(v_i)$, since $z(x_s)=h_s$ and $c_{s^{-i},i}=c_{s,i}$.
Truncation leaves it unchanged. Thus
\begin{equation}\label{eq:diag}
 B_s(g(x_s))=t\sum_i p_i(v_i)=tm\qquad(s\in\Omega).
\end{equation}

For $x,y\in S_X$ the scaled coordinate differences are at most
$2Kt=\varepsilon$. Since truncation is $1$-Lipschitz,
\[
 |B_s(g(x)-g(y))|\le\sum_i |p_i(z(x)-z(y))|
 \le d\norm{z(x)-z(y)}\le D\norm{x-y}.
\]
It follows that $\norm{g(x)-g(y)}_Y\le\max\{\varepsilon,\norm{x-y}\}$.
On any $\varepsilon$-net $N$ separation therefore makes $g|_N$
$1$-Lipschitz. Apply the pair property to obtain an $L$-Lipschitz
$F:X\to Y$ with error at most $A\varepsilon$ on $N$.
For every $x\in S_X$, choosing $a\in N$ within $\varepsilon$ yields
\begin{align*}
 \norm{g(x)-F(x)}_Y &\le\norm{g(x)-g(a)}_Y+
 \norm{g(a)-F(a)}_Y+\norm{F(a)-F(x)}_Y\\
 &\le(1+A+L)\varepsilon.
\end{align*}
Consequently, by \eqref{eq:diag},
\begin{equation}\label{eq:low}
 B_s(F(x_s))\ge tm-D(1+A+L)\varepsilon .
\end{equation}

On the other hand, $\norm{x_s-x_{s^{(i)}}}\le
2\norm{h_s-h_{s^{(i)}}}\le4t$. The coordinate part of the norm gives
\[
 |F(x_s)_{s^{-i},i}-F(x_{s^{(i)}})_{s^{-i},i}|\le4tL/K=t/4.
\]
Averaging uniformly in $s$ and pairing each sign vector with its
flip gives
\[
 \E_s\,s_i F(x_s)_{s^{-i},i}
 =\tfrac12\E_s\,s_i\big(F(x_s)_{s^{-i},i}-
                        F(x_{s^{(i)}})_{s^{-i},i}\big)\le t/8.
\]
Summing over $i$ bounds $\E_s B_s(F(x_s))$ by $tm/4$.
Comparing with \eqref{eq:low} gives
\[
 \tfrac34 tm\le12d(1+A+L)\cdot32Lt,\qquad
 m\le512dL(1+A+L).
\]
Since $n=m+1\le2m$, we conclude that
$\sqrt n\le d=2m/d\le1024L(1+A+L)\le3072L^2A$.
\end{proof}

\section{Smoothing on the whole space}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
Write $1/\infty=0$. Fix $\varepsilon>0$, an $\varepsilon$-net $N$
of the unit sphere of $\ell_q^n$, a normed space $Y$ and a
$1$-Lipschitz map $f:N\to Y$. Translate $f$ so that it vanishes at
one net point. Then $\norm{f(a)}_Y\le2$ throughout $N$.
Choose a nearest point $\nu(x)\in N$ for each $x$ on the sphere,
breaking ties by a fixed ordering of $N$ so that $\nu$ is Borel.
Define $H(0)=0$ and
\[
 H(x)=\min\{\norm x_q,1\}\,f\big(\nu(x/\norm x_q)\big)
 \qquad(0\ne x\in\R^n).
\]
This bounded Borel map agrees with $f$ on $N$. Its values lie in
the finite-dimensional subspace spanned by $f(N)$, where all the
integrals below are taken.

We first claim that
\begin{equation}\label{eq:rough}
 \norm{H(x)-H(y)}_Y\le4\norm{x-y}_q+2\varepsilon .
\end{equation}
For $0<r=\norm x_q\le s=\norm y_q$, changing the radial factor
costs at most $2(s-r)$. Changing the nearest point costs at most
$\min\{r,1\}(\norm{x/r-y/s}_q+2\varepsilon)$ at the smaller factor.
Now $r\norm{x/r-y/s}_q\le\norm{x-y}_q+s-r\le2\norm{x-y}_q$.
The case of a zero argument follows from $\norm{H(x)}_Y\le2\norm x_q$.

Use the probability density $p(t)=\cos^2(\pi t/2)$ on $[-1,1]$,
extended by zero elsewhere. For $\sigma>0$ put
\[
 \rho_\sigma(z)=\sigma^{-n}\prod_{j=1}^n p(z_j/\sigma),\qquad
 G(x)=\int_{\R^n} H(x+z)\rho_\sigma(z)\,dz .
\]
The kernel is compactly supported and $C^1$. Changing variables
before differentiating and using boundedness of $H$ gives
$D_vG(x)=-\int H(x+z)D_v\rho_\sigma(z)\,dz$ with continuous
derivative. On $(-1,1)$ the logarithmic derivative
$\psi(t)=p'(t)/p(t)=-\pi\tan(\pi t/2)$ has mean zero under $p$
and second moment $\pi^2$, since $\psi^2p=\pi^2\sin^2(\pi t/2)$
there. For independent $Z_j$ of density $p$, Cauchy--Schwarz gives
\begin{equation}\label{eq:variation}
 \int_{\R^n}|D_v\rho_\sigma(z)|\,dz
 =\frac1{\sigma}\E\left|\sum_j v_j\psi(Z_j)\right|
 \le\frac{\pi}{\sigma}\norm v_2 .
\end{equation}
At zeros of the kernel its derivative vanishes.

To keep the coefficient of $\norm{x-y}_q$ in \eqref{eq:rough},
fix a Euclidean unit vector $\theta$ and integrate along lines
$z=w+t\theta$, $w\perp\theta$. Each nonzero slice
$r(t)=\rho_\sigma(w+t\theta)$ is unimodal. Indeed, $\log p$ is
concave on $(-1,1)$ and the positive set of the slice is an interval.
Choose a point of maximum $t_*$ on this line. Then
\[
 \int_{\R} r'(t)\,dt=0,\qquad
 \int_{\R}|t-t_*|\,|r'(t)|\,dt=\int_{\R} r(t)\,dt.
\]
The second identity follows by integrating by parts on each side
of $t_*$, using the sign of $r'$ on each side. Subtracting the
constant $H(x+w+t_*\theta)$ inside the integral against $r'$ and
applying \eqref{eq:rough} gives
\[
 \left\|\int_{\R} H(x+w+t\theta)r'(t)\,dt\right\|_Y
 \le4\norm\theta_q\int_{\R}r(t)\,dt+
      2\varepsilon\int_{\R}|r'(t)|\,dt .
\]
This also holds on zero slices. Neither side involves the choice
of $t_*$. Integrating over $w$, using \eqref{eq:variation} and
rescaling the direction gives
\[
 \norm{D_vG(x)}_Y\le4\norm v_q+\frac{2\pi\varepsilon}{\sigma}\norm v_2
 \le\left(4+\frac{2\pi\varepsilon n^{1/2-1/q}}{\sigma}\right)\norm v_q .
\]
Take $\sigma=2\pi\varepsilon n^{1/2-1/q}/(L-4)$. Integration along
segments shows that $G$ is $L$-Lipschitz on all of $\ell_q^n$.
Since $\rho_\sigma$ is supported on $[-\sigma,\sigma]^n$,
\eqref{eq:rough} yields, for every $a\in N$,
\[
 \norm{G(a)-f(a)}_Y\le4\sigma n^{1/q}+2\varepsilon
 =\left(2+\frac{8\pi\sqrt n}{L-4}\right)\varepsilon.
\]
Undoing the translation gives the required map.
\end{proof}

\section*{Scope of the formalization}
The accompanying Lean~4 project covers Theorem~\ref{thm:lower}
and the divergence and power assertions of Question~13. Its entry
point is \texttt{SphereNet.naor\_question13}. The definition of
\texttt{SphereNet.Pair} quantifies over real normed targets in
\texttt{Type 0}, without completeness. This suffices for the lower
bound because its test target is the range of a linear map between
finite real array spaces, with the induced supremum norm.
Theorem~\ref{thm:upper} is proved only in this paper.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed all proofs, wrote the manuscript
and the Lean code, and conducted the internal reviews.
There has been no independent human verification.

\end{document}